\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.97in,vmargin=0.91in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage{graphicx,caption,placeins}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={Flat-band confinement and the cost of long channels in stationary fermion reservoirs},pdfauthor={Mark Gladden}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\CAR}{\operatorname{CAR}}\newcommand{\D}{\mathcal D}
\newcommand{\cH}{\mathcal H}\newcommand{\fixed}{\mathrm{flat}}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\title{Flat-band confinement and the cost of long channels in stationary fermion reservoirs}\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider a periodic chain with a fixed finite-range, number-conserving one-particle Hamiltonian. At any fixed positive finite inverse temperature, if each jump is supported in an interval of uniformly bounded length, stationarity of the full Fock-space Gibbs state confines every jump to the algebra of the flat modes on all sufficiently large rings. This holds for nonlinear and inhomogeneous noise, arbitrary coherent control, and bands with crossings. A flat energy permits some compact preserving noise. With the physical Hamiltonian as coherent drift, compact primitive reservoirs exist on arbitrarily large rings exactly when all bands are flat. We then solve a different finite-volume problem on the six-mode hopping ring: the least fraction of thermal graded-derivative activity assigned to channels not supported on a neighboring pair. The optimum changes formula when the dimensionless inverse temperature equals the natural logarithm of three, where the fraction equals one twenty-eighth. A primitive linear reservoir attains the bound against arbitrary nonlinear competitors. A separate interference estimate controls tails inside individual jumps without identifying those tails with the sharp channel fraction.
\end{abstract}

\section{What can a local reservoir act on?}
A chain of decoupled dimers has two flat bands even when its Bloch matrix depends on momentum. Each dimer can be thermalized separately by adding and removing its two energy modes. Suppose instead that just one band is flat and the other disperses. A local dephaser built from a compact flat eigenmode still preserves equilibrium. Could a nonlinear jump touch a dispersive mode by using a flat orbital as an auxiliary degree of freedom? Could differently placed jumps cancel one another's population flux? Our first result rules out dispersive noise on all sufficiently large rings, without requiring any one summand to fix equilibrium. Our second result asks what happens when the range restriction is relaxed on one particular ring. A small amount of long-channel activity suffices at high temperature, but its minimum fraction approaches one at low temperature.

The stationarity test behind both results is the change in a single thermal occupation. That change is a signed combination of two \emph{positive} norms of derivatives of the original jump. On an interval, the derivatives have short Fourier series irrespective of the number of creation and annihilation operators in the jump. In the band problem the Fourier restriction competes with an exponential of an algebraic energy. On the six-mode ring there are only two positive energies, and the same restriction becomes a one-variable optimization.

\paragraph{Relation to earlier results.}
The two-block proof of the graded occupation identity below is already in \cite[Sec.~3.1, Eqs.~(6)--(7)]{announce}.
The appendix of the earlier compact-jump paper \cite{announce} directs readers to its deferred-findings note. That note already states eventual multiband confinement and the primitive criterion for physical drift. We develop their proofs here, not a first announcement. It also gives an opposite-site occupation witness and minimizes a six-site population residual for a pair bath \emph{without} long channels. That witness already gives the first-branch lower bound here, not the full two-branch optimum. Here stationarity is exact: the cost is the fraction of derivative activity carried by long channels. The strict KMS criterion of \cite{kms} assumes reversibility and already uses the finite-grid and algebraic-exponential argument in its Appendix B; its weighted projection defect and its minimum-support question on six sites are neither this fraction nor the distance of an individual jump from a pair algebra. A dimerized-ring obstruction and specific interacting examples \cite{dimer} do not identify the surviving modes of a mixed spectrum. Tsai \cite{tsai} independently proves scalar-jump rigidity for translation sums on a dispersive one-band infinite chain and for individually placed jumps on sufficiently large nearest-neighbor rings. The latter covers pair jumps on six sites but does not price their exact repair. We do not reprove a scalar nearest-neighbor threshold, an interacting criterion or a protected spectral-mass bound.

For linear jumps the mode occupation balance is already the diagonal covariance equation \cite[Eq.~(2) and App.~A]{zb}; see also \cite[Eqs.~(45)--(46)]{fga} for gain and loss. This balance needs no uniqueness assumption. The momentum covariance of a unique steady state in finite-range, translation-invariant quasifree systems has rational entries \cite{zb}, and Gaussian tangent-space projection extends beyond quadratic dynamics \cite{ko}. For a faithful Gaussian target, \cite[Prop.~3]{paired} gives a positive same-patch realization of quadratic derivatives and, with unrestricted coherent control, an equivalence for the existence of stationary noise. It does not preserve the full trajectory. Here vanishing of two derivative norms excludes dispersive components of each \emph{original} jump. Overlapping intervals also differ from one designated dissipative subsystem \cite{chl}, and strict support from the decaying tails of thermal samplers \cite{thermal}. Our statements concern support in the algebra of the canonical anticommutation relations (CAR), not the spin support of a Jordan--Wigner representation.

\section{Stationarity and mode occupations}
There are $m$ fermion orbitals at each cell of $\mathbb Z/N\mathbb Z$; the Hilbert space is the full, unconditioned Fock space on $mN$ modes. Write $c_{x,a}$ for the annihilation operators and
\[
 c_a(k)=N^{-1/2}\sum_{x=0}^{N-1}e^{-ikx}c_{x,a},
 \qquad k\in\mathcal K_N=\{2\pi j/N:0\le j<N\}.
\]
The Hamiltonian and thermal state are
\begin{equation}\label{eq:H}
 h(z)=\sum_{r=-D}^D h_rz^r,\quad h_{-r}=h_r^\dagger,\quad
 H_N=\sum_{k\in\mathcal K_N}c(k)^\dagger h(e^{ik})c(k),\quad
 \rho=Z_N^{-1}e^{-\beta H_N}.
\end{equation}
Here $h$, the individual support bound $R$ measured in cells, and $0<\beta<\infty$ are fixed as $N$ varies. On-site energies may be included in $h_0$. Stationarity means
\begin{equation}\label{eq:L}
 0=\mathcal L(\rho)=-i[K,\rho]+\sum_\alpha \D[L_\alpha](\rho),\qquad
 \D[L](\rho)=L\rho L^\dagger-\tfrac12\{L^\dagger L,\rho\}.
\end{equation}
$K$ may be any Hermitian operator, including a nonlocal one. Each jump may be any element of the CAR algebra of \emph{its own} interval of at most $R$ consecutive cells. The family is finite at each size, with no size-independent bound on its number or strengths. It need not be translation covariant. We use \emph{primitive} for a semigroup with a unique faithful attracting state.

Decompose an operator into its two homogeneous parity components $L_p$, with $\varepsilon=(-1)^p$. For a mode $b$ set
\[
 d_b L_p=bL_p-\varepsilon L_pb,\qquad
 e_b L_p=b^\dagger L_p-\varepsilon L_pb^\dagger,\qquad
 \|A\|_\rho^2=\Tr(\rho A^\dagger A).
\]
These graded derivatives vanish on modes orthogonal to the supporting one-particle space. The parity splitting changes neither a jump's support bound nor its occupation tests. The full original dissipator need not equal the parity-split dissipator.

\begin{lemma}[Occupation flux]\label{lem:flux}
Let $b$ be an energy eigenmode of \eqref{eq:H} with occupation $f=(1+e^{\beta E})^{-1}$ and $n=b^\dagger b$. Then
\begin{equation}\label{eq:flux}
 \Tr(n\D[L](\rho))=\sum_{p=0}^1\left[(1-f)\|d_bL_p\|_\rho^2-f\|e_bL_p\|_\rho^2\right],
 \qquad \Tr(n[K,\rho])=0.
\end{equation}
\end{lemma}
\begin{proof}
Evenness of $n$ and $\rho$ eliminates the mixed-parity terms in the trace. Order mode $b$ first. In its occupation basis $\rho=\diag((1-f)\tau,f\tau)$ with the \emph{same} remaining-mode state $\tau$ in both blocks, because the grand-canonical state factorizes in normal modes. For a homogeneous $L_p=\left(\begin{smallmatrix}U&V\\W&T\end{smallmatrix}\right)$ write $J=T-\varepsilon U$. Direct multiplication gives
\[
 d_bL_p=\begin{pmatrix}W&J\\0&-\varepsilon W\end{pmatrix},
 \qquad
 e_bL_p=\begin{pmatrix}-\varepsilon V&0\\-\varepsilon J&V\end{pmatrix}.
\]
Their squared norms are respectively $\|W\|_\tau^2+f\|J\|_\tau^2$ and $\|V\|_\tau^2+(1-f)\|J\|_\tau^2$. The terms in $J$ cancel in \eqref{eq:flux}, leaving the incoming minus the outgoing population, $(1-f)\|W\|_\tau^2-f\|V\|_\tau^2$. Cyclicity of the trace gives the coherent identity since $[n,\rho]=0$.
\end{proof}
\section{Exact confinement on finite grids}
A flat energy is a constant eigenvalue branch of $h(e^{ik})$, not merely an energy constant on a finite set of sampled momenta. At regular momenta group equal eigenvalues of persistent multiplicity into spectral blocks. At an isolated meeting of branches, continue their one-parameter analytic subspaces to the crossing. A dispersive vector does not become a flat vector just by having the same energy there. Let $\cH_{\fixed,N}$ be the direct sum of the resulting flat subspaces over $\mathcal K_N$. This convention agrees with the isolated-band convention for a simple separated spectrum.

\begin{theorem}[Confinement]\label{th:conf}
For every fixed $h,\beta,R$ as above there exists $N_0(h,\beta,R)$ such that for every $N\ge N_0$, \eqref{eq:L} implies $L_{\alpha,p}\in\CAR(\cH_{\fixed,N})$ for every jump and parity component. Equivalently, both graded derivatives of every $L_{\alpha,p}$ vanish on every dispersive mode. Thus in the absence of flat bands the dissipator vanishes. Neither linearity of the noise, reversibility, nor a constraint on $K$ is required.
\end{theorem}

\subsection{Two rate matrices and their signs}
At a grid momentum, form the Gram matrices from the jumps without normalizing their strength,
\begin{align*}
 Q_{ab}(k)&=\sum_{\alpha,p}\langle d_{c_a(k)}L_{\alpha,p},
 d_{c_b(k)}L_{\alpha,p}\rangle_\rho,\\
 B_{ab}(k)&=\sum_{\alpha,p}\langle e_{c_a(k)}L_{\alpha,p},
 e_{c_b(k)}L_{\alpha,p}\rangle_\rho,
\end{align*}
where $\langle U,V\rangle_\rho=\Tr(\rho U^\dagger V)$. Put $A=Q^{T}$. Both $A$ and $B$ are positive semidefinite. The transpose cannot generally be dropped. An annihilator $b=u^\dagger c(k)$ has conjugated coefficients in $d_b$ and unconjugated coefficients in $e_b$, so its two rates are $u^\dagger A u$ and $u^\dagger B u$.

For each jump unwrap its own interval, writing its sites as $x_0+j$ for $0\le j<R$. The annihilation derivative in one orbital is a common phase times $N^{-1/2}\sum_j e^{-ikj}d_{c_{x_0+j,a}}L_p$. The creation derivative has the opposite phases. On the physical grid these are the correct Fourier factors even when the interval crosses the chosen seam. Dropping the common phase gives a positive Gram extension of each summand to \emph{all} real $k$. Consequently $A(k),B(k)$ are restrictions of positive matrix Laurent polynomials of degree $\le d=R-1$. The thermal inner products in their coefficients may vary with $N$. No factorization of a positive matrix polynomial or assumption on off-diagonal covariance is needed.

Let $\lambda_s(k)$ be a distinct energy on a regular arc and $\Pi_s(k)$ its spectral projection. Apply Lemma~\ref{lem:flux} to an orthonormal basis of the block and sum. At each grid point on this arc,
\begin{equation}\label{eq:balance}
 \tr(\Pi_s A)=e^{-\beta\lambda_s}\tr(\Pi_s B).
\end{equation}
For a simple band this is the single-population equality. For a block of persistent multiplicity it is its trace, not a choice of preferred basis. Each trace on either side is nonnegative.

\subsection{Why a finite ring gives an identity}
For simple bands separated on the full circle the maps in \eqref{eq:balance} are regular around that circle. One can quotient the real space of Hermitian Laurent pairs by the kernel of the continuum constraints. In any basis of the quotient the integrated Gram matrix of the constraint functions is positive definite: its quadratic form is the integral of a squared continuous norm, which vanishes only on the kernel. Its equally spaced Riemann sums converge in norm, so the grid and continuum maps have identical kernels for all sufficiently large $N$. A compactness argument for a sequence of normalized baths would not suffice. Such baths might have a flat limit but a nonzero dispersive component at \emph{every} finite size.

For crossings the following localized version is more convenient. On a regular open arc $I$ the functions
\[
  k\longmapsto \tr(\Pi_s A)-e^{-\beta\lambda_s}\tr(\Pi_s B)
\]
form a finite-dimensional real space as $A,B$ run over \emph{all} Hermitian Laurent pairs of degree at most $d$. Its dimension is at most $2m^2(2d+1)$. The image space, unlike the actual pair of noise symbols, is independent of $N$.

\begin{lemma}[Eventual sampling]\label{lem:sample}
For a fixed finite-dimensional space of continuous functions on an open arc, restriction to the equally spaced $N$-point grid in that arc is injective for all sufficiently large $N$.
\end{lemma}
\begin{proof}
If the dimension is $q>0$, the evaluations at points of the arc span the dual: an annihilator of their span would be the zero function. Choose $q$ independent evaluations. Their matrix in a fixed basis remains invertible when each point moves in a sufficiently small, pairwise disjoint neighborhood. Every sufficiently fine grid meets every such neighborhood. The zero-dimensional case is immediate.
\end{proof}

There are only finitely many exceptional real momenta to exclude: take the square-free part of the characteristic polynomial over $\mathbb C(z)$ and exclude poles of its coefficients and zeros of its nonzero discriminant. Identically repeated eigenvalues are handled as blocks before this step. On each remaining regular arc and for each distinct real branch choose a subarc. Lemma~\ref{lem:sample} turns \eqref{eq:balance} on that grid into an identity on that subarc for all large $N$. Analyticity extends it along the regular arc. If the exceptional set is empty, one may first cut the circle at any point. The maximum of the finitely many thresholds, enlarged to allow the unwrapped supports, depends on $h,\beta,R$, never on the pair of rate matrices realized at a particular size. The argument gives no sharp size threshold.

\subsection{Exponential obstruction and recovery of the original jump}
On a regular arc each $\lambda_s$ is algebraic in $z=e^{ik}$. The block projection is algebraic as well, since there
\[
 \Pi_s=\prod_{j\ne s}\frac{h-\lambda_j I}{\lambda_s-\lambda_j}
\]
with the product over distinct energies. Both traces in \eqref{eq:balance} are algebraic germs. If $\lambda_s$ is nonconstant and the second trace is nonzero on a subarc, their ratio equals $e^{-\beta\lambda_s}$. Put all the algebraic germs on a common compact connected algebraic covering surface, where they have meromorphic continuations. A nonconstant meromorphic function on a compact surface has a pole. At a pole of $\lambda_s$, its exponential has an essential singularity, whereas the ratio is meromorphic. The arc has accumulation points in the domain of the lifted identity. Removing the poles of the energy and ratio leaves a connected surface, so the identity holds also on a punctured neighborhood of the energy pole. This contradicts its singularity type. If the second trace vanishes identically, the first does too. Both vanish on each dispersive branch.

By positivity, $\tr(\Pi_s A)=0$ implies $A^{1/2}\Pi_s=0$, and likewise for $B$. At excluded real momenta the same annihilation follows by continuity: a real-analytic Hermitian one-parameter family admits local analytic eigenvalues and orthonormal eigenvectors through a crossing \cite{rellich}. For a flat energy the sum of the eigenprojections belonging to branches identically equal to it agrees with the unique block projection just off the crossing. Its limit is therefore independent of the analytic frame. The complementary continued dispersive vectors are limits of vectors already annihilated by $A,B$; continuity gives annihilation at the crossing itself. In the absence of flat branches $A=B=0$ already on the regular arcs.

Now take a \emph{physical} dispersive grid vector $u$. The appropriate quadratic forms of $A$ and $B$ are sums of squared norms. Each of $d_{u^\dagger c(k)}L_{\alpha,p}$ and $e_{u^\dagger c(k)}L_{\alpha,p}$ has zero thermal norm, which by faithfulness makes the actual operator zero. Finally choose a real Majorana basis adapted to the dispersive and flat subspaces and expand $L_{\alpha,p}$ in ordered Clifford monomials of its parity. The graded commutator with a basis Majorana kills monomials not containing it and removes that Majorana, up to sign and a factor of two, from monomials containing it. The latter images are distinct basis monomials. Vanishing of all dispersive derivatives therefore leaves only flat monomials. With no flat subspace the only even possibility is a scalar and the odd part is zero. This proves Theorem~\ref{th:conf}.

\section{Which confined reservoirs exist?}
\begin{corollary}\label{cor:con}
There exists some uniformly bounded jump range permitting nonzero Gibbs-preserving dissipation on arbitrarily large rings if and only if $h$ has a flat energy; for existence one may take $K=H_N$. With coherent drift fixed to $K=H_N$, there exists some uniformly bounded jump range permitting a primitive Gibbs-preserving reservoir on arbitrarily large rings if and only if every band is flat.
\end{corollary}
\begin{proof}
For compact eigenfunctions of periodic finite-range operators see \cite[Thm.~8]{kuchment}. For a flat energy $E$, the Laurent polynomial $\det(h(z)-EI)$ vanishes on an arc, hence identically. Thus $h(z)-EI$ has a nonzero kernel over $\mathbb C(z)$. Clear denominators in a nonzero rational kernel vector to obtain a Laurent-polynomial vector. Its Fourier coefficients form a compact eigenvector of the real-space Hamiltonian on every sufficiently large ring. It is not identically zero after periodization once the ring is longer than its support. Zeros at individual momenta do not matter. The associated annihilator $a$ satisfies $[H_N,a]=-Ea$. The nonscalar Hermitian jump $a^\dagger a$ commutes with the target, so its dephaser preserves it; alternatively, use loss and gain with rate ratio $f_E/(1-f_E)$ for gain to loss. For a simple isolated flat band a nonzero column of $\operatorname{adj}(h-EI)$ also works. For persistent multiplicity that adjugate can vanish, which is why the kernel argument is used. The converse follows from Theorem~\ref{th:conf}. This proves existence at \emph{some} range, not every prescribed $R$.

For sufficiency we use a spectral-projector version of the polynomial filter in \cite[Thm.~1 and App.~B.4]{kms}. Strict locality of the all-flat projectors is explicit in \cite[Eqs.~(2)--(3)]{sr}. Normal-mode gain and loss with a unique thermal state are already treated in \cite[Claim~4.2 and App.~C]{fga}. When the distinct energies $E_1,\dots,E_q$ are all flat, their projectors $P_j=\prod_{\ell\ne j}(h-E_\ell I)/(E_j-E_\ell)$ have degree at most $D(q-1)$. For every site-orbital basis vector $e$ use $a(P_j e)$ and $a(P_j e)^\dagger$ with rates $1-f_j$ and $f_j$, respectively. Each jump fits into $2D(q-1)+1$ consecutive cells. The frame sum $\sum_e |P_j e\rangle\langle P_j e|=P_j$ makes this dissipator the same as normal-mode loss and gain on every mode, with positive rates and thermal ratio. It fixes the full product Gibbs state. To see attraction, a peripheral eigenobservable of the Heisenberg generator has a purely imaginary eigenvalue. Invariance and faithfulness applied to the dissipation identity
\[
 \mathcal L^\dagger(X^\dagger X)-\mathcal L^\dagger(X^\dagger)X
 -X^\dagger\mathcal L^\dagger(X)=
 \sum_\alpha[L_\alpha,X]^\dagger[L_\alpha,X]
\]
force it to commute with every jump. In the normal-mode representation the jumps span all creators and annihilators, so this observable must be scalar. A finite-dimensional unital completely positive semigroup is bounded and has no peripheral Jordan block. It therefore converges to its unique invariant expectation. Conversely, when there is a dispersive band, on large rings an even dispersive occupation commutes with every flat jump and with $H_N$. This nonconstant conserved observable precludes primitivity.
\end{proof}

\paragraph{A coherent resonance.}
The last converse uses $K=H_N$. Consider two cells each with a damped flat orbital $a_x$ of energy $2$ and an orbital $d_x$ of dispersion $-2\cos k$. In the normalized symmetric and antisymmetric modes indexed by $\pm$, $d_+$ has energy $-2$ and $d_-$ has energy $2$. Supply on-site thermal gain and loss on both $a_x$ and add to $H_N$ the Hermitian term
\[
 g(a_+^\dagger d_+^\dagger+d_+a_+ +a_-^\dagger d_-+d_-^\dagger a_-).
\]
The creation term changes energy by $2+(-2)=0$, and the exchange term by $2-2=0$. Thus the added drift commutes with $H_N$ and preserves the target. Neither $d_+^\dagger d_+$ nor $d_-^\dagger d_-$ commutes with it for $g\ne0$. At $\beta=0.7$, $g=0.4$, numerical diagonalization of the 256-dimensional generator reports one zero eigenvalue (tolerance $10^{-9}$) and a real-part gap of approximately $0.25$. This two-cell control rules out inferring conservation from confinement alone. It does not classify primitive mixed-band reservoirs for arbitrary $K$ along an unbounded sequence of ring sizes.
Figure~\ref{fig:res} distinguishes the two energy resonances in this control.
\begin{figure}[!htb]
\centering
\includegraphics[width=.97\linewidth]{assets/resonance.pdf}
\caption{Energy bookkeeping in the two-cell control. (a) Only $k=0$ and $\pi$ are physical momenta. Rings mark the flat orbital at energy $2$; filled dots mark the dispersive orbital at $-2\cos k$. Both markers coincide at $\pi$. (b) At $k=0$ a flat and a dispersive excitation can be created or removed together; at $\pi$ they can exchange. Neither process changes the energy. The curves show the Bloch symbol, not additional modes of the two-cell ring.}
\label{fig:res}
\end{figure}

\FloatBarrier
\section{The cost of long channels on six modes}
We now keep the system finite and remove the support constraint on some of the channels. Set $N=6$ with one orbital per cell, zero chemical potential, hopping $t>0$, and $z=\beta t>0$. In this section $z$ is a dimensionless inverse temperature, not the Laurent variable of \eqref{eq:H}. The energies and occupations are
\[
 k_j=2\pi j/6,\qquad E_j=2t\cos k_j,\qquad f_j=(1+\exp(2z\cos k_j))^{-1}.
\]
Call a represented channel short if its jump is supported on one site or in a neighboring pair, including the pair across the seam. All other jumps are long. For a jump of mixed parity sum the contributions of its two parity components. Its nonnegative activity is
\begin{equation}\label{eq:S}
 S(L)=\frac{1}{6}\sum_{p=0}^1\sum_{x=0}^5
 \left(\|d_{c_x}L_p\|_\rho^2+\|e_{c_x}L_p\|_\rho^2\right).
\end{equation}
For a family let $S_{\rm s},S_{\rm l}$ be the sums over short and long channels. Activity ignores scalar gauges. Overall time rescaling multiplies both activities by the same factor. Unitary mixing may change which channels are short, so we optimize over representations as well as generators. We exclude $S_{\rm s}+S_{\rm l}=0$, where the fraction would be undefined.

\begin{theorem}[Sharp long-channel fraction]\label{th:eta}
Among all representations of generators fixing this Gibbs state with positive total activity, allowing arbitrary nonlinear jumps and any $K$, the minimum of $S_{\rm l}/(S_{\rm s}+S_{\rm l})$ is $u(z)/(1+u(z))$, where
\begin{equation}\label{eq:u}
 u(z)=\begin{cases}
  2p^3/[3(1+p)^2],\qquad p=\tanh(z/2),&0<z\le\log3,\\
  (e^z-3+2e^{-2z})/6,&z\ge\log3 .
 \end{cases}
\end{equation}
The fraction is $1/28$ at the common endpoint. A primitive linear bath with $K=H_6$ attains it.
\end{theorem}

\subsection{From gradients to a convex cost}
By Parseval the contribution \eqref{eq:S} of any family is $6^{-1}\sum_j(a_j+b_j)$, where $a_j,b_j$ are the annihilation- and creation-derivative squared norms at momentum $k_j$, summed over that family. For a short family the two rates $a_{\rm s}(k),b_{\rm s}(k)$ are nonnegative degree-one trigonometric polynomials \emph{on the circle}, as in the proof of Theorem~\ref{th:conf}. Long channels contribute nonnegative grid values $A_j,B_j$. Lemma~\ref{lem:flux} gives
\begin{equation}\label{eq:6balance}
 (1-f_j)(a_{\rm s}(k_j)+A_j)= f_j(b_{\rm s}(k_j)+B_j).
\end{equation}
Allow all nonnegative $A_j,B_j$ and all such short polynomials, without requiring a full stationary density matrix at this stage. This is a relaxation, so its optimum is a lower bound for the physical problem.

If $S_{\rm s}=0$ the fraction is one. Otherwise normalize $S_{\rm s}=1$ and minimize $S_{\rm l}$; the ratio increases with this cost. Reflection $k\mapsto-k$ permits averaging out sine terms at no cost. Translation $k\mapsto k+\pi$ accompanied by exchange of gain and loss permutes the six equations since $f_{k+\pi}=1-f_k$. The same averaging preserves positivity and both activity sums. Thus a minimizing family in the relaxed problem can be taken with
\[
 a_{\rm s}(x)=\tfrac12-vx,\qquad b_{\rm s}(x)=\tfrac12+vx,\qquad
 x=\cos k,\quad -\tfrac12\le v\le\tfrac12.
\]
Here the two constants are equal by the exchange symmetry and sum to one by Parseval. The slope bound is precisely circle positivity. If the displayed short bath alone is used, its residual at $x>0$ is $r(x)=\tfrac12\tanh(zx)-vx$ and $r(-x)=-r(x)$. For $r>0$ the cheapest correction at that mode is $B=r/f$, $A=0$; for $r<0$ it is $A=-r/(1-f)$, $B=0$. Indeed adding both rates while preserving their signed difference can only increase their sum.

Write $p=\tanh(z/2)$ and $T=\tanh z$. The breakpoints of the convex cost are $v=T/2$ at $x=1$ and $v=p$ at $x=1/2$. They satisfy $T/2<p$ and $T/2<1/2$. One opposite pair has $|x|=1$, and two pairs have $|x|=1/2$. Below both breakpoints both pair costs strictly decrease with $v$ and above both they strictly increase. Between the breakpoints, including the interval cut off by feasibility, the mean correction cost is
\[
 U(v)=\frac{2v-T}{3(1+T)}+\frac{2(p-v)}{3(1-p)}.
\]
Its slope $2/[3(1+T)]-2/[3(1-p)]$ is negative. It follows that $v_*=\min(p,1/2)$ is optimal. The value $U(v_*)$ simplifies to \eqref{eq:u} using $T=2p/(1+p^2)$ and $e^z=(1+p)/(1-p)$. At $z=\log3$ one has $p=1/2$ and $U=1/27$.

\begin{figure}[!htb]
\centering
\includegraphics[width=.97\linewidth]{assets/six-mode.pdf}
\caption{What changes at $z=\log 3$ on the six-mode ring. (a) The optimizing slope follows $\tanh(z/2)$ until circle positivity caps it at $1/2$; the dashed curve continues the uncapped slope. (b) The solid curve is the exact represented long-channel fraction $u/(1+u)$ from \eqref{eq:u}. Circles show the grid-program costs at ten temperatures converted to fractions after normalizing $S_{\rm s}=1$. The marked value is $1/28$, not the cost $u=1/27$.}
\label{fig:eta}
\end{figure}

\subsection{From grid equations to a stationary bath}
Take real $\alpha,\gamma\ge0$ with $\alpha^2+\gamma^2=1/2$ and $2\alpha\gamma=v_*$. For each site supply the translates
\[
 L_{x,-}=\alpha c_x+\gamma c_{x+1},\qquad
 L_{x,+}=\alpha c_x^\dagger-\gamma c_{x+1}^\dagger .
\]
Their summed loss and gain rates are $1/2+v_*\cos k$ and $1/2-v_*\cos k$. Add the single Fourier-mode loss $\sqrt{B_j}\,c(k_j)$ or gain $\sqrt{A_j}\,c(k_j)^\dagger$ selected by the sign of $r(\cos k_j)$ above. At the positive extreme energy the extra gain rate is $(2v_*-T)/(1+T)$, with the same loss rate at the negative extreme. At the two positive middle energies the extra loss rate is $(p-v_*)/(1-p)$, with gain at their negative partners. The four middle corrections vanish when $z\le\log3$. The two extreme corrections remain nonzero for all $z>0$. Every nonzero Fourier correction has a coefficient at every one of the six sites and hence is genuinely long in this representation.

Fourier transformation on the translated short jump families diagonalizes their dissipator. Now each momentum has independent loss and gain, satisfying the thermal ratio by \eqref{eq:6balance}. Each pair fixes the full product Gibbs state, not just its diagonal occupations. At finite $z$ both final rates are positive: the short rates have sum one and a positive thermal ratio cannot leave a single unpaired nonzero rate. Thus all normal-mode creators and annihilators appear, and the attraction argument of Corollary~\ref{cor:con} applies. The represented short channels in the original translates have $S_{\rm s}=1$; the long Fourier corrections have $S_{\rm l}=U(v_*)$. This proves Theorem~\ref{th:eta}, including attainability rather than just feasibility of its relaxed rates.

At high temperature the fraction is $z^3/12+O(z^4)$. At low temperature the complementary short fraction is asymptotic to $6e^{-z}$. The crossover is saturation of the positivity constraint on the local slope, not a thermodynamic phase transition (Fig.~\ref{fig:eta}).

\section{A different question about tails in a jump}
A long channel can have a large short part. Equation~\eqref{eq:u} prices the \emph{entire} channel, not its tail alone. To see what survives for the latter question take $W=\sum_j w_jn_j$ with
\[
 (w_0,\ldots,w_5)=\tfrac12(-1,1,-1,1,-1,1),\qquad
 c=\tanh(z/2)-\tfrac12\tanh z>0,\quad C=\tfrac32(1+\tanh z).
\]
Up to normalization and the hopping-sign convention this is the opposite-site witness of \cite{announce}: $W=-\tfrac12\sum_x c_x^\dagger c_{x+3}$. Put $Q(L)=\Tr(W\D[L](\rho))$. Every short jump satisfies $Q(L)=cS(L)$. Indeed, reflection leaves the weights and occupations unchanged, so sine terms in its rates contribute zero to the weighted sum. Write the remaining rates as $a_0+a_1 x$ and $b_0+b_1 x$. The flux difference between $x$ and $-x$ is $(a_1-b_1)x+(a_0+b_0)\tanh(zx)$. In $Q$, the coefficients of this difference for $x=1$ and $x=1/2$ are $-1/2$ and $1$, respectively. The linear term cancels and $a_0+b_0=S(L)$.

For unrestricted jumps \eqref{eq:flux} gives $|Q(L)|\le CS(L)$, since $C=6\max_j|w_j|\max(f_j,1-f_j)$. In the direct sum of all parity and momentum derivative spaces take the inner product $\tfrac16\sum\langle\cdot,\cdot\rangle_\rho$. The derivative map sends $L$ to a vector of squared norm $S(L)$. By \eqref{eq:flux}, the polarized form of $Q$ on such vectors has real diagonal multipliers $6w_j(1-f_j)$ and $-6w_jf_j$. Each has absolute value at most $C$. Hence for a decomposition of each homogeneous jump $L_\alpha=U_\alpha+V_\alpha$, with $U_\alpha$ in an allowed short interval of the same parity, the cross form is bounded in absolute value by $C\sqrt{S(U_\alpha)S(V_\alpha)}$. Summing and using Cauchy--Schwarz, stationarity implies
\[
 0=\sum_\alpha Q(L_\alpha)\ \ge\
 cS_U-2C\sqrt{S_US_V}-CS_V.
\]
The coherent contribution vanishes since $[W,\rho]=0$. For one core of a mixed-parity jump, both parity components must use the same candidate interval. Sum their squared residuals there before minimizing over intervals.

With positive total activity, quotient the jump space by the scalars, which are exactly the joint derivative kernel by the Majorana argument above. For each interval its local algebra is a linear subspace; project onto it in the activity inner product, then choose the least squared residual among the finitely many intervals. Orthogonality gives $S_U+S_V=S_{\rm total}$, although the \emph{flux} cross term need not vanish. When $S_U>0$ solve the quadratic inequality for $\sqrt{S_V/S_U}$. The result is
\begin{equation}
 \frac{S_V}{S_U+S_V}\ \ge\ \frac{v_0^2}{1+v_0^2},
 \qquad v_0=\sqrt{1+c/C}-1 .
\end{equation}
If $S_U=0$, the remainder fraction is one. This lower bound is not known to be sharp. It is a statement in a target-weighted graded-derivative norm, not in a norm of expansion coefficients. Neither activity quantity is a canonical Choi weight, a trace distance to equilibrium, or a mixing-speed estimate.
\section{Finite checks and limits}
A six-mode Fock-matrix calculation checks the transposed Gram convention on a two-orbital, three-cell dispersive symbol with off-diagonal Bloch entry $1+0.6e^{-ik}$ and real hopping coefficients. A parity-mixed polynomial on the wrapped interval of cells $2,0$ gives the same band flux by \eqref{eq:flux} and direct matrix multiplication to within $3\times10^{-18}$. Compact thermal dimer jumps in a three-cell all-flat example fix the full target to Frobenius residual below $4\times10^{-15}$. In a two-cell example with a flat energy mixed into two dispersive bands by a Laurent-polynomial change of basis, a flat-mode number dephaser also fixes the target (residual below $6\times10^{-16}$). These are checks of actual stationary or instantaneous flux matrices, not proofs of the large-ring theorem.

Conditioning matters even before a crossing. For the simple separated symbol
\[
 h(k)=\begin{pmatrix}
 0.54&1.3+0.6e^{-ik}\\ 1.3+0.6e^{ik}&-0.08
 \end{pmatrix}
\]
at $\beta=0.7$ and $N=24$, exact rational elimination of the algebraically invisible directions followed by 80-decimal-digit evaluation gives smallest sampled quotient Gram eigenvalues $7.581\times10^{-10}$, $1.384\times10^{-20}$ and $5.856\times10^{-33}$ at $R=1,2,3$. The quotient dimensions are $8,16,24$, using unnormalized Pauli/trigonometric representatives. Figure~\ref{fig:ssh} shows the minima relative to the largest eigenvalue in each quotient. A double-precision Gram calculation cannot reliably distinguish the last two values from zero. These are finite-grid diagnostics, not certified bounds on $N_0$ or continuum eigenvalues.

\begin{figure}[!htb]
\centering
\includegraphics[width=.94\linewidth]{assets/ssh-quotient.pdf}
\caption{Conditioning at $N=24$ and $\beta=0.7$, after exact removal of the algebraically invisible directions. Each marker uses the 80-digit calculation in the indicated quotient dimension. The dashed reference is the spacing above one in binary64, not a certified error bound or a threshold for confinement.}
\label{fig:ssh}
\end{figure}

For Theorem~\ref{th:eta}, a grid program with separate gain and loss correction variables at each of the six momenta reproduces $u(z)$ at ten temperatures from $z=0.05$ to $4$ with maximum absolute error below $8\times10^{-15}$. Table~\ref{tab:fock} uses the full 64-dimensional target. The local-only column removes the Fourier corrections from the attaining bath, leaving a nonzero full-state drift. The repaired column restores those corrections. Both columns are Frobenius norms.

\begin{center}\begin{minipage}{.98\linewidth}
\captionsetup{type=table}\caption{Full-state drift of the attaining six-mode bath, with and without the long channels. The second column is the long-channel activity fraction; the last two columns give Frobenius norms of the drift.}
\label{tab:fock}
\centering\small
\renewcommand{\arraystretch}{1.11}\setlength{\tabcolsep}{12pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
$z$ & Long fraction & Local only & Repaired\\
\midrule
$0.2$   & $0.000546$ & $0.000367$ & $<4\times10^{-17}$\\
$0.8$   & $0.018841$ & $0.03044$  & $<4\times10^{-16}$\\
$\log3$ & $1/28$     & $0.08341$  & $<4\times10^{-16}$\\
$2$     & $0.42450$  & $0.34574$  & $<3\times10^{-15}$\\
$4$     & $0.89583$  & $0.97104$  & $<2\times10^{-14}$\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}

Random even and odd pair polynomials at all six positions, including the seam, give the short-channel identity $Q=cS$ to within $4\times10^{-16}$ in these five tests of temperature; all 60 tests of the polarized cross-term bound also pass. The cross tests use a fixed off-pair linear or bilinear remainder appropriate to the parity, not an optimized remainder. These computations check signs, normalization and attainment; universal optimality follows from the proof, not the samples.

Positive finite $\beta$ and the unconditioned Gibbs state matter. At $\beta=0$ on-site balanced loss and gain preserve the maximally mixed state even for dispersive bands. At zero temperature the target can lose faithfulness. Conditioning on number or parity invalidates the common factor $\tau$ in the two occupation blocks. Neither theorem covers arbitrary local spin jumps, interactions, size-dependent band symbols or support radii growing with system size. Population tests do not in general determine interband covariance drift or imply a same-range multiband replacement of the full generator by linear jumps.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}